\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=25mm,bottom=26mm,headheight=14pt,headsep=10mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,graphicx,xcolor,fancyhdr}
\usepackage{microtype}
\definecolor{ink}{HTML}{17344A}
\definecolor{sea}{HTML}{006B70}
\usepackage[colorlinks,linkcolor=sea,citecolor=sea,urlcolor=sea,pdfauthor={Bo Zhou},pdftitle={The exact cost of returning a borrowed register}]{hyperref}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\parthead}[1]{\par\vspace{8pt}\noindent{\large\bfseries\color{ink}#1}\par\nobreak\vspace{2pt}\noindent\ignorespaces}
\newcommand{\topic}[1]{\par\noindent{\large\bfseries\color{sea}#1}\par\nobreak\vspace{3pt}\noindent\ignorespaces}
\newcommand{\proofnote}[1]{\par\vfill\hrule\vspace{5pt}\noindent{\footnotesize\textbf{Verification.} #1\par}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\small\color{sea}RESEARCH NOTE\quad $\cdot$\quad 23 December 2026}\par\vspace{8pt}
{\LARGE\bfseries\color{ink}The exact cost of returning\\[3pt]a borrowed register\par}
\vspace{5pt}
{\normalsize Bo Zhou\par}
{\small Shanghai Jiao Tong University\par}
{\small ORCID: \href{https://orcid.org/0009-0002-2407-244X}{0009-0002-2407-244X}\par}
\end{center}
\medskip
\noindent A message must pass through a register whose initial contents are unknown and must be restored. Each read and write intertwines two fixed operators. We give an exact formula for the length of a shortest protocol. In a two-dimensional example, four calls suffice over the rationals and modulo every integer $n>1$. Over the integers the same task requires six. Thus even the collection of all finite-modulus optima can miss a pair of calls.

\parthead{1.\quad A length formula for arbitrary orderings}
Let $R$ be a unital ring and fix $A,B\in R$. A call changes just one register by left multiplication and addition,
\[
 W_D:\ h\gets h+Dx,\quad BD=DA,\qquad
 U_C:\ y\gets y+Ch,\quad AC=CB.
\]
We require $(x,h,y)\mapsto(x,h,y+Tx)$ on every input. The registers may be elements of $R$ itself. For a matrix ring over a commutative ring we can equivalently use column vectors, testing them on the coordinate basis. Each allowed coefficient set is closed under addition and negation.

\begin{theorem}
A target $T$ is reachable exactly when $T=\sum_{i=1}^t C_iD_i$ for admissible reads and writes. For a nonzero reachable target take the least such $t$. Every protocol uses at least $t+1$ writes and at least $t+1$ reads. One protocol attains both bounds. The zero target has length zero.
\end{theorem}

\begin{proof}
Number the $w$ writes and the $r$ reads separately in chronological order. The final auxiliary register is $h+(\sum_jD_j)x$, and the contribution of the initial $h$ to the output is $(\sum_iC_i)h$. Both coefficient sums vanish. The transferred coefficient can be grouped in two ways,
\[
 T=\sum_{i=1}^r C_i P_i=\sum_{j=1}^w Q_jD_j,\qquad
 P_i=\sum_{W_j\text{ before }U_i} D_j,\quad
 Q_j=\sum_{U_i\text{ after }W_j} C_i .
\]
For $T\ne0$ both lists are nonempty. Subtract $P_r$ from every $P_i$ in the first sum and $Q_w$ from every $Q_j$ in the second. Neither sum changes, and the last term of each vanishes. Differences remain admissible, so $t\le r-1$ and $t\le w-1$ for any ordering.

Conversely, given a factorization, set $D_0=0$. For $i=1,\ldots,t$ apply $W_{D_i-D_{i-1}}$ followed by $U_{C_i}$. At read $i$ the auxiliary register holds $h+D_ix$. Finish with $W_{-D_t}$ and $U_{-\sum_i C_i}$. The first restores the register and the second cancels all contributions of its initial contents.
\end{proof}

\newpage
\topic{2.\quad A gap invisible at every finite modulus}
For column vectors of length two take $T=I$ and
\[
 A=\begin{pmatrix}3&10\\1&3\end{pmatrix},\qquad
 B=\begin{pmatrix}3&5\\2&3\end{pmatrix}.
\]
\begin{proposition}
The minimum length is six over $\mathbb Z$, four over $\mathbb Q$, and four over $\mathbb Z/n\mathbb Z$ for each $n>1$.
\end{proposition}
\begin{proof}
Over the integers $BD=DA$ gives
\[
 D=\begin{pmatrix}a&5c\\c&2a\end{pmatrix},\qquad
 \det D=2a^2-5c^2 .
\]
Modulo five the determinant is $0$, $2$, or $3$, ruling out either integer unit. A single product $CD=I$ is impossible. Two products suffice. Take
\[
 D_1=\operatorname{diag}(1,2),\quad C_1=\operatorname{diag}(-4,-2),\qquad
 D_2=C_2=\begin{pmatrix}0&5\\1&0\end{pmatrix}.
\]
The four intertwining relations follow by multiplication, and the contributions are $-4I$ and $5I$. This gives length six by the theorem.

For each $n>1$ write $n=2^ku$ with $u$ odd. Set $a=1$, $c=u$ in the displayed family. The determinant $\Delta=2-5u^2$ is odd and coprime to $u$. Choose $v\Delta\equiv1\pmod n$. Then
\[
 C=v\begin{pmatrix}2&-5u\\-u&1\end{pmatrix}
\]
is the inverse of $D$ and satisfies $AC=CB$. Over $\mathbb Q$ take $D=D_1$ and its inverse. The nonzero target has one term in each case.
\end{proof}

\parthead{3.\quad What the length measures}
The write may depend on the modulus. The determinant obstruction concerns a single integral protocol. For example, at $n=10$ one can use $u=5$ and $v=3$, although the associated integer determinant is $-123$.

For the integer example, the six calls in order are
\[
 W_{D_1},\quad U_{C_1},\quad W_{D_2-D_1},\quad U_{C_2},\quad
 W_{-D_2},\quad U_{-C_1-C_2}.
\]
The middle write saves a separate clearing step between the two contributions.

Local conjugacy without integral conjugacy has classical precedents, including \href{https://arxiv.org/abs/2109.02130}{Afandi, Example 2.3}. Here the factorization length quantifies the extra work needed when no single invertible intertwiner exists. Unknown borrowed inputs also occur in \href{https://arxiv.org/abs/1506.03777}{Xu's reversible logic synthesis}. Our cost counts entire admissible block calls. Comparison with \href{https://arxiv.org/abs/quant-ph/0302002}{CNOT synthesis by Patel, Markov and Hayes} would require a separate implementation cost for each block.

\proofnote{In \texttt{Solution.lean}, \texttt{ReturnDepth.exact\_depth} gives the minimum for a nonzero target of least product length $t$. The all-input example is \texttt{ReturnDepth.six\_vs\_four}.\par\noindent\textbf{AI use.} Bo Zhou initiated and directed the research and coordinated the exploration. OpenAI Astra agents materially contributed to mathematical formulation, derivations, examples, Lean formalization, literature study, verification and writing. No independent full human proof review or journal peer review is claimed.}
\medskip\par\par\noindent\textbf{Formalization and provenance.} The \href{https://github.com/nbhby/borrowed-register-depth/tree/22f85b609e0b0ce5111da230dcdc3a8071d040da}{fixed Lean source snapshot} is publicly available, with its statement--proof mapping and verification instructions. The two selected declarations are independently mechanically verified and archived in the public \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-24-000071&version=1}{Palomar record PALOMAR-2026-12-24-000071 (version 1)}. The source is licensed under Apache-2.0; this does not license the paper. The work was motivated by arithmetic and operational constraints in \href{https://github.com/openai/math/tree/main/preprints/Arithmetic-tensor-geometry-December-11-2026}{Arithmetic Tensor Geometry (11 December 2026)}.
\end{document}